\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,xcolor}
\usepackage[letterpaper,left=1.04in,right=1.04in,top=1.02in,bottom=0.98in]{geometry}
\definecolor{ink}{RGB}{21,59,84}
\definecolor{accent}{RGB}{0,103,101}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=accent,urlcolor=accent,
pdftitle={The permanent graph lies outside the real polynomial hierarchy},pdfauthor={Sayed Barez}]{hyperref}
\makeatletter
\def\ps@articleheads{%
  \def\@oddhead{\vbox{\hbox to\textwidth{\footnotesize\sffamily\color{ink}SAYED BAREZ\hfil The permanent graph and the real polynomial hierarchy}\vskip4pt{\color{ink}\hrule height .35pt}}}%
  \let\@evenhead\@oddhead
  \def\@oddfoot{\hfil\small\sffamily\color{ink}\thepage\hfil}%
  \let\@evenfoot\@oddfoot}
\makeatother
\allowdisplaybreaks
\newtheorem{mainthm}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{corollary}[lemma]{Corollary}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Per}{\operatorname{per}}
\newcommand{\PH}{\mathsf{PH}}
\newcommand{\PAR}{\mathsf{PAR}}
\newcommand{\bc}{\underline L}
\newcommand{\cl}{\overline}

\newcommand{\dd}{\mathrm d}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}The permanent graph lies outside the\\[3pt]real polynomial hierarchy\par}
\vspace{9pt}
{\large Sayed Barez\par}
\vspace{4pt}
{\normalsize December 12, 2026\par}
\end{center}
\begin{abstract}
We prove that $\mathsf{PH}_{\mathbb R}\subsetneq\mathsf{PAR}_{\mathbb R}$ in the ordered Blum--Shub--Smale model using the degree-component lower bound of OpenAI. The separating language is the graph of the permanent. We convert a quantified real test for a polynomial graph or threshold on an open set into an approximating arithmetic circuit over $\mathbb C$. The size bound depends on the widths of the real quantifier blocks along a single path and allows arbitrary finite Boolean combinations. The proof represents negation by a compact minimum and controls the derivatives of optimal values through algebraic differential identities. With polynomially bounded resources, the $n\times n$ permanent requires $\Omega(\log n/(\log\log n)^2)$ real quantifier blocks. The same lower bound holds for the number of real prover replies with finite private coins. We also exclude exact volume comparison from the real polynomial hierarchy even for polytopes arbitrarily close to a box and having the face lattice of a cube.
\end{abstract}

\section{Introduction}

Can a polynomial-time real verifier check a permanent by alternating a fixed number of witness and challenge blocks? Even with order tests and unbounded real witnesses, the arithmetic lower bound below rules this out. The main difficulty is controlling the cost of a failed search when witnesses can escape to infinity.

For $\deg f\le d$, let $\bc_d(f)$ denote complex border size as in Barez~\cite{B}. Use a fixed division-free circuit with scalar slots and output degree at most $d$ for every slot choice. Require $f$ to lie in the Zariski closure of its coefficient image. Count slots, variables and binary arithmetic gates. Intermediate degrees are unrestricted.

Allow arbitrary finite Boolean combinations and blocks quantifying over $\R^w$, $w\ge1$. Push negations to the comparisons by dualizing blocks. On each root-to-atom path, $N\ge2$ bounds both the number of coordinates (free and quantified) and the arithmetic cost of the atomic test. We allow arbitrary real constants, order tests and division on defined paths. A decision tree unfolds into a disjunction of accepting paths. For an absolute $A\ge 2$ put
\[
   W_A=\max_{\text{paths}}\ \prod_{\text{real blocks on path}} A(1+w).
\]
The empty product is one. Boolean branching is free.

\begin{mainthm}[Real graph transfer]\label{th:transfer}
Suppose that, for all $x$ in a nonempty open subset of $\R^r$ and all $y$ in an open interval containing the values of $f$ on that subset, a formula as above accepts $(x,y)$ exactly when $y=f(x)$, where $f$ is a real polynomial of degree at most $d$. For absolute constants $A,C$,
\[
      \bc_d(f)\le \big((N+1)(d+1)W_A\big)^C .
\]
The same conclusion holds if the test specifies a strict or weak upper or lower threshold for $f$ on that cylinder.
\end{mainthm}

\begin{mainthm}[Separation]\label{th:sep}
Assume the degree-component lower bound in OpenAI~\cite[Theorem 1.1]{O}. In the ordered Blum--Shub--Smale model the graph of the real permanent belongs to $\PAR_{\R}\setminus\PH_{\R}$. In particular,
\[
                      \PH_{\R}\subsetneq\PAR_{\R}.
\]
For $N=n^{O(1)}$, a formula for the graph or a threshold of the $n\times n$ permanent has some path on which
\[
        \sum_i\log(1+w_i)=\Omega\!\left(\frac{(\log n)^2}{(\log\log n)^2}\right).
\]
Consequently it needs $\Omega(\log n/(\log\log n)^2)$ blocks, with a further factor of $\log n$ for bounded widths. The lower bounds hold on every open input patch as in Theorem~\ref{th:transfer}.
\end{mainthm}

\paragraph{Earlier work.}
B\"urgisser~\cite[Corollary 1.5]{Bu} bounded approximative complexity in terms of graph decision complexity and degree, including randomized decisions with two-sided error. The complex graph transfer of Barez~\cite{B} handles quantified equality tests by tracking irreducible components through projections and complements. Real quantifiers can cut out a half-line whose complex closure forgets its endpoint. We instead retain the values and differentials of continuous optimization problems. Everett's real certificates project~\cite{EM} treats existential, universal and existential--universal real graphs. Its open problems include the universal--existential order, general polynomial thresholds at the second level and membership of the permanent graph in $\PH_{\R}$. The argument below addresses all three. It uses the presentation and extraction steps of~\cite{B}. It does not assume the real two-block theorem.

\paragraph{How the two steps fit together.}
For a strict inequality we introduce a positive margin. Negation requires failure at \emph{every} positive margin. For instance, $-s^2$ is negative for all $0<s\le 1$, yet no positive constant separates its values from zero. A penalty proportional to $s^D$ works if $D$ is large enough. Section 4 bounds the cost of this power using the degrees of the algebraic pieces constructed in Section 3. Those pieces remember first derivatives. At an optimum a short convex combination cancels derivatives in the optimization variables, even at a nonsmooth point. A differential identity then recovers the derivatives in the input variables for the next optimization.

\paragraph{Scope.}
The proof uses an open set of field inputs and formal polynomial identities. It gives no separation of Boolean $\mathsf P$ from $\mathsf{NP}$, of $\mathsf P_{\R}$ from $\mathsf{NP}_{\R}$, or of adjacent levels inside either polynomial hierarchy. Its arithmetic lower bound is an external input.

\section{Algebraic tools and the cost of a branch}

All varieties in the argument are complex affine varieties, with closures taken in the Zariski topology unless otherwise specified. We use the following facts from~\cite[Definition 3.1, Lemmas 3.2, 4.1 and 4.2, Section 6]{B}. Appendix~\ref{sec:appendix} gives the arguments for the operations used here.

A presentation of a $b$-dimensional irreducible variety has $b$ independent parameters $u$ and a square system $E(u,a)=0$ given by shared arithmetic circuits. Over an iterated Puiseux tower above $\cl{K(u)}$, a chosen root has invertible $E_a$. The system constants belong to the corresponding tower over the small algebraically closed constant field $K$. At each level the series field is the union of Laurent series fields in all fractional powers of a new variable. To take a residue, require nonnegative order and pass to the constant coefficient, starting with the outermost variable. Only the designated visible coordinates must have successive residues, and their residue is generic on the variety. Count parameters, unknowns, equations, gates and slots. Ramification and pole orders carry no charge. The finitely many constants in any one construction can be taken in a common small field inside $\C$.

\begin{itemize}
\item Products add costs. Use independent parameters, put the systems side by side and embed the towers in a common longer tower, preserving the order of the levels in each. The roots still have block diagonal invertible Jacobian. The independent parameter tuples give the generic point of the product. Adjoining free coordinates costs their number.
\item Polynomial coordinates given by a circuit may be appended by explicit equations. Projecting to the closure of a coordinate image costs one change to coordinate parameters. One keeps the old system once, by the exact parameter lemma of~\cite{B}.
\item On a variety in $b'$ visible coordinates, impose equations of combined circuit size $s$. Any chosen irreducible component of the intersection costs an additional $O((b'+1)(b'+s+1))$. As long as the current component is larger than the target, cut by an equation nonzero on it, retaining a divisor through the target. If all equations held identically, maximality would already give the target. There are at most $b'$ drops. The divisor and exact parameter lemmas charge only additions.
\item A presentation of size $L$ of the graph of a degree-$d$ polynomial gives border size $(L+d+1)^{O(1)}$. Make the input coordinates exact parameters. Taylor-expand the chosen simple solution to order $d$ using $E_a^{-1}$ as scalar advice. Truncated homogeneous convolution and the same inverse at each order have polynomial cost. Translate the expansion back. Coefficientwise derivatives commute with the iterated residues, so the resulting coefficients specialize to those of the polynomial. Polynomial identities on the coefficient image survive this specialization, as in~\cite[Section 6]{B}.
\end{itemize}

In the projection and cut statements the ambient cost is determined by the visible coordinates. For clarity, if $E(u,a)=0$ is the incoming system and $r$ is a new tuple of coordinate parameters, the new system retains $E$ and appends $r(u,a)=v$, with $u$ now among the unknowns. The Schur complement is the derivative of $r$ along the old root. It is invertible by independence of the parameters at the residue and characteristic zero. The series substitution justifying the new parameter choice is the content of~\cite[Lemma 3.2]{B}. A large hidden system is never recopied inside each new equation. We track a second quantity, the logarithm of ordinary affine degree, to control strict tests.

\begin{lemma}[Degree accounting]\label{lem:cost}
For an irreducible variety $V$ let its cost be the size of its chosen presentation plus $1+\log_2\deg V$. In a product of $q$ pieces of cost at most $L$, followed by a polynomial number of linear or quadratic cuts in polynomially many visible coordinates and a coordinate projection, every selected component image has cost at most
\[
                        qL+\operatorname{poly}(N),
\]
where those polynomial bounds are in $N$. Appending a polynomial map of circuit size $s$ and projecting costs an additional $O(s)+\operatorname{poly}(N)$ when its input and output dimensions are polynomial in $N$.
\end{lemma}
\begin{proof}
The presentation estimates were just given. For degrees use the affine B\'ezout inequality for closed varieties over $\C$~\cite[Lemma 2.13]{GW}. It bounds the sum of degrees of irreducible components of an intersection by the product of the two degrees. A cylinder has the same degree as its base, so intersecting product cylinders gives degree at most the product. For linear projection the degree of the image closure is at most the source degree. Intersect the image with generic complementary affine linear spaces meeting the dense image, then cut source fibers by generic additional affine hyperplanes to their dimension. Each of the finitely many generic image points contributes at least one point. This also proves the inequality if the generic fibers have positive dimension. For a polynomial map add one variable and one equation of degree at most two per gate before projecting. The graph is isomorphic to the source, and its log degree increases by at most the number of gates. The presentation can append gate equations directly with triangular Jacobian, so their cost is linear even when $s$ is large.
\end{proof}

\section{First derivatives of compact optima}

In coordinates $(x,v,p)\in\C^m\times\C\times\C^m$ call an irreducible variety a contact piece if the following identity holds in its function field:
\[
                   \dd v=\sum_i p_i\,\dd x_i.                 \tag{1}
\]
A cover of a continuous locally Lipschitz semialgebraic function $h$ on $\R^m$ consists of finitely many contact pieces containing, between them, $(x,h(x),Dh(x))$ throughout a dense open semialgebraic smooth locus. Its cost is the largest individual cost from Lemma~\ref{lem:cost}. No sum over the pieces is charged.

\begin{lemma}[Specialization and recovery]\label{lem:contact}
Identity (1) persists on every irreducible subvariety and descends through dominant maps when the displayed coordinates descend. Each contact piece has dimension at most $m$. To obtain a cover it suffices that the projections to $(x,v)$ contain the value graph over a dense open set.
\end{lemma}
\begin{proof}
For specialization it suffices to pass to a prime divisor. Indeed one can reach the prescribed subvariety by successive divisor cuts as in Section 2. Normalize the current variety. A prime above the divisor has codimension one by finiteness, surjectivity and preservation of dimension. Its generic point is smooth since the normalization is regular in codimension one and the field has characteristic zero. The pulled-back regular form $\dd v-\sum p_i\dd x_i$ vanishes generically, hence at this point by local freeness of the differentials on the smooth locus. Passing to the residue field gives the identity upstairs over the divisor. It descends because differentials of a field inject after scalar extension into those of a larger field in characteristic zero. This follows by extending a transcendence basis. The same argument proves descent for a dominant map.

On the smooth locus differentiate (1) to obtain $\sum_i\dd p_i\wedge\dd x_i=0$. The tangent image in the symplectic $(x,p)$-space is isotropic and the tangent projection is injective by (1). Hence the dimension bound.

Discard pieces not dominant over $x$ by avoiding their proper closed image closures. A dominant piece has dimension $m$, and its value projection has irreducible hypersurface closure $Q(x,v)=0$. Here $Q_v$ is generically nonzero by separability. Differentiating $Q$ and using independence of the $\dd x_i$ gives $Q_{x_i}+Q_v p_i=0$ identically on the piece. Avoid the projection closures of the loci $Q_v=0$ inside these pieces, which have dimension below $m$. Over the reals remove the boundaries of the finitely many closed sets $\{x:Q(x,h(x))=0\}$. This leaves a dense open semialgebraic set. On it every applicable equation holds locally, and implicit differentiation now gives $p=Dh$. A proper complex algebraic subset cannot contain a real open set. This proves recovery.
\end{proof}

Polynomial leaves have polynomial cost in the circuit size and variable count by differentiating their circuits. Finite maxima or minima inherit the union of the covers, since on a dense open set some argument agrees locally with the answer. Adding dummy coordinates, negating a function or adding a polynomial to it preserves (1) by the chain rule, with only the corresponding product or polynomial map cost.

\begin{lemma}[Compact optimum]\label{lem:opt}
Suppose $h(x,z)$ has a cover of cost $L$, with $z$ of length $w$ and $m+w\le N$. For a fixed nonempty closed bounded box $B$, either the maximum or minimum over $z\in B$ has a cover of cost
\[
                         (w+1)L+\operatorname{poly}(N).
\]
\end{lemma}
\begin{proof}
The maximum $g$ is semialgebraic by the Tarski--Seidenberg theorem and locally Lipschitz by compactness and local Lipschitz continuity of $h$. Apply the same argument to the negative of the function for a minimum, reversing the signs of the value and gradient at the end. These linear sign changes preserve degree and cost at most a polynomial in the visible dimension. Choose an optimizer $z$ at $x$ and let $J$ be the coordinates free on its minimal face. Take limits of gradients from the full dense open locus in the cover as $(x',z')$ tends to $(x,z)$. Their set is nonempty and compact by local Lipschitz continuity. Each limit belongs with $(x,z,h(x,z))$ to some closed piece.

Zero belongs to the convex hull of the restrictions of these limits to $J$. Otherwise strict separation gives a unit direction along the face in which the directional derivative of $h$ is bounded below by a positive constant on the dense open locus in a neighborhood. Indeed, otherwise a convergent subsequence of bounded gradients would contradict strict separation. A sufficiently short segment in that direction starting at the optimizer stays on the face. Approximate it by parallel segments in the full space meeting the exceptional set only finitely often. Such translates are dense by Fubini and semialgebraicity, since the exceptional set has smaller dimension and a semialgebraic subset of a line of measure zero is finite. The mean value theorem on the intervening intervals and continuity at their ends give a strictly positive increase proportional to length. Pass to the original segment by continuity, contradicting maximality. For $J$ empty the zero condition is void.

By Carath\'eodory choose $q\le |J|+1$ such limits with weights $\lambda_i$ realizing zero. For each possible face and tuple of pieces take their product and adjoin the weights and $p$ as free coordinates. Impose equal base coordinates $(x,z)$, common value $v$, the fixed face coordinates and the equations
\[
        \sum_i\lambda_i=1,\qquad
        \sum_i\lambda_i p_{z,J}^{(i)}=0,\qquad
        p=\sum_i\lambda_i p_x^{(i)} .
\]
Only containment of the actual optimizers is needed, so we may forget signs of weights. On each irreducible component the input identities remain valid by Lemma~\ref{lem:contact}, applied to the image closures of its projections. Multiply them by $\lambda_i$ and sum. The free $z$ terms cancel and the fixed coordinates have zero differential. Thus $\dd v=p\,\dd x$ descends to the closure of the projection onto $(x,v,p)$. These finitely many pieces cover all values. Lemma~\ref{lem:contact} supplies gradients on a dense open set. This last step is why only $w+1$ limits, independent of the number of input coordinates, suffice. Lemma~\ref{lem:cost} gives the cost.
\end{proof}

\section{Strict tests, complements and unbounded witnesses}

Represent a predicate $S$ by a globally defined, locally Lipschitz continuous semialgebraic $F$ with
\[
        x\in S\quad\Longleftrightarrow\quad
        \exists s\in(0,1]\quad F(x,s)\ge 0.                    \tag{2}
\]
Require that a successful $s$ remains successful when decreased within this interval. The real variable $s$ serves as a margin. For $p\ge0$ take $F=p$ and for $p>0$ take $F=p-s$. Equality uses two weak tests. Intersections use minima and unions use maxima. For finite intersections the least of the successful margins works.

\begin{lemma}[Complement]\label{lem:neg}
If $F$ has a cover of cost $L$, the complement has a representation of cost $O(L)+\operatorname{poly}(N)$. Specifically one may take $D=2^{\lceil L\rceil}$ and
\[
           G(x,t)=\min_{0\le s\le 1}\{-F(x,s)-t s^D\}.         \tag{3}
\]
\end{lemma}
\begin{proof}
Every dominant contact piece has a nonzero polynomial relation $P_i(x,s,V)$ of degree at most $D$ for its value, by the dimension and projection bounds. These finitely many zero sets cover the value graph everywhere by density and continuity. For any fixed $x_0$ the relations could specialize to zero polynomials. Choose a common generic real vector $b$ so that none is identically zero after substituting $x=x_0+ub$. Divide each substituted relation by its largest common power of $u$ and set $u=0$. The resulting nonzero polynomials in $(s,V)$ still cover $F(x_0,s)$. For each fixed $s$ this follows by taking $u$ tending to zero along a subsequence with a single active index.

Suppose $x_0\notin S$. Then $V=F(x_0,s)$ is strictly negative for $0<s\le1$. In each specialized relation divide out the largest power of $V$. Its constant term $q(s)$ is a nonzero polynomial of degree at most $D$. For sufficiently small positive $s$, $|q(s)|\ge c s^D$ for some $c>0$. The other terms together are bounded by $C|V|$ since the values remain bounded. Taking the worst of finitely many constants, and using compactness away from zero, yields
\[
                   -F(x_0,s)\ge c_{x_0}s^D \qquad(0<s\le1)
\]
with $c_{x_0}>0$. At zero use continuity. Hence some $0<t\le1$ succeeds in (3). Conversely any successful $s>0$ in (2) makes (3) negative for every $t>0$. The new margins are nested. Appending $-t s^D$ and its two partials uses $O(1+\log D)$ gates by repeated squaring. Apply Lemma~\ref{lem:cost} once to this map and Lemma~\ref{lem:opt} in one optimization variable.
\end{proof}

Before beginning the recursion replace each unbounded real coordinate by $u/(1-u^2)$ with $|u|<1$. This maps the open interval onto $\R$. Express universal quantification as the complement of existential quantification of a complement. Work with numerator and denominator pairs on each arithmetic path, guarding divisors and using the product of numerator and denominator for sign. The cleared comparisons are polynomial even at assignments outside the guards. On valid inputs the disjunction of accepting guarded paths is exact. The circuit size of each comparison stays polynomial, with sharing within the path.

For an existential block the representation is
\[
  F_{\exists}(x,s)=\max_{u\in[-1,1]^w}
       \min\{F(x,u,s),\,1-u_1^2-s,\ldots,1-u_w^2-s\}.
\]
A positive margin forces every coordinate into the open interval. Conversely shrink a successful margin to meet the finitely many strict guards. A universal block uses this operation and two applications of Lemma~\ref{lem:neg}. Thus a block of width $w$ costs at most $C_0(1+w)(L+P(N))$ for an absolute $C_0$ and a fixed polynomial $P$. At Boolean gates take the largest child cost. Give every leaf all the coordinates in scope on its path from the outset, even those it ignores. This avoids any repeated charges for dummy variables along a chain of Boolean gates. Only a constant number of extra coordinates is needed at a given step. Absorb the additive cost by tracking $L+P(N)$ and increasing $A$. At the root the cost is at most $\operatorname{poly}(N)W_A$.

\section{Recovering the graph}

\begin{proof}[Proof of Theorem~\ref{th:transfer}]
Work on a local cylinder $U\times I$ with $U$ open and $I$ an open interval containing all the values $f(x)$ for $x\in U$. Use (2) with free coordinates $(x,y)$. The relatively closed sets
\[
             \{x\in U:F(x,f(x),1/j)\ge0\},\qquad j=2,3,\ldots,
\]
cover $U$ by nesting. Baire's theorem gives a ball where one $s_0=1/j$ works throughout. Shrink the ball so that a fixed closed interval $[b,c]\subset I$ contains all the corresponding values in its interior. At any $x$ there, $F(x,y,s)\le0$ for $y\in[b,c]$ and $s\in[s_0,1]$. A positive value would by continuity give one at a false $y$. Every zero has $y=f(x)$, and at least one such zero exists.

Apply Lemma~\ref{lem:opt} to the function
\[
 H(x,a)=\max_{\substack{b\le y\le c\\s_0\le s\le1}}
                 \big(F(x,y,s)+ay\big).
\]
At every smooth point of $H$, the derivative $H_a$ equals the $y$-coordinate of every maximizer. Indeed, holding a maximizing pair fixed gives an affine lower support of slope $y$ in the $a$ direction. For $(x',a')\to(x,0)$ every limit point of maximizing pairs maximizes at $(x,0)$ by compactness and continuity. Thus along smooth points $H_a(x',a')\to f(x)$.

For each contact piece meeting $a\ne0$, project with closure onto $(x,a,p_a)$. Its dimension is at most $r+1$ by Lemma~\ref{lem:contact}, and it is irreducible and not contained in $a=0$. Its cut by $a=0$ therefore has dimension at most $r$. These finitely many cuts together contain $(x,0,f(x))$ for all $x$ in the ball, by approximation from the dense open locus with $a\ne0$. The complex graph of $f$ is irreducible of dimension $r$, and its part over a real open ball is Zariski dense by the polynomial identity principle. Hence after dropping the zero coordinate, one component is exactly the complex graph. The cost of its presentation is at most $\operatorname{poly}(N)W_A$ by Section 2 and Lemma~\ref{lem:opt}. The extraction statement of Section 2 proves the bound.

For example, if $T(x,y)$ decides $y\le f(x)$, the graph is given by
\[
               T(x,y)\ \wedge\ \neg\exists z\, (z>y\wedge T(x,z)).
\]
On a local cylinder require also $z\in I$. For a strict threshold first take the complement. For the opposite order reverse the comparison. This adds at most one scalar block on any path and only constant overhead in the bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:sep}]
For $X\in\R^{n\times n}$ let
\[
               \Per_n(X)=\sum_{\sigma\in S_n}\prod_{i=1}^n X_{i,\sigma(i)} .
\]
OpenAI~\cite[Theorem 1.1]{O} gives a lower bound $\exp(c(\log n)^2/(\log\log n)^2)$ for all sufficiently large $n$ on the degree-$n$ component border size over $\C$, of characteristic zero. The source counts binary $+,-,\times$ gates, gives free inputs and permits all other output degrees. Projection to the degree-$n$ coefficients takes a closure into the closure of the projected image. Since the permanent is homogeneous, this lower bound applies to $\bc_n(\Per_n)$ as well.

Taking logarithms in Theorem~\ref{th:transfer} gives, for a positive absolute $c'$,
\[
 c'\frac{(\log n)^2}{(\log\log n)^2}
       \le \log(N+1)+\log(n+1)+\log W_A .
\]
For polynomial $N$ the first two terms are of smaller order. Since $w_i\ge1$, the factor $A$ per block contributes at most a constant times $\log(1+w_i)$. This proves the path bound. Each fixed level of $\PH_{\R}$ has a fixed number of polynomial-length blocks and a polynomial-time verifier. Unfold its computation at each length into the allowed paths. This would contradict the bound.

For the upper bound, use a balanced sum indexed by $n$ binary column choices of $\lceil\log_2(n+1)\rceil$ bits each. An invalid tuple or a repeated column contributes zero. Otherwise the leaf contributes the product of the selected entries, one per row. A final comparison tests the answer. The depth is $O(n\log(n+1))$, and a local wire and its validity can be determined from its address and the length in polynomial time. This is a uniform parallel real circuit. We use the standard inclusion $\PH_{\R}\subseteq\PAR_{\R}$ by parallel quantifier elimination for fixed block counts, as recorded in~\cite[Section 6]{BCJM} and~\cite[Section 2]{EM}. Its hypotheses allow polynomially many coordinates per block and an ordered real polynomial-time verifier.
\end{proof}

\begin{corollary}[Complex block widths]
For the complex permanent graph, with complex equality tests, the same lower bound on $\sum_i\log(1+w_i)$ holds. In particular a bounded number of scalars per block requires $\Omega((\log n)^2/(\log\log n)^2)$ blocks.
\end{corollary}
\begin{proof}
Restrict the free matrix and claimed value to real inputs. Replace each complex quantified coordinate by its real and imaginary parts and simulate the arithmetic in pairs. A nonzero divisor has nonzero squared modulus. Each block width doubles and each operation has constant overhead. Theorem~\ref{th:sep} applies, and $\log(1+2w)\le 2\log(1+w)$.
\end{proof}

\section{Interactive proofs with finite private coins}

A verifier may send real or Boolean messages and use private fair random bits. The prover knows the input, remembers the entire visible transcript and can be computationally unbounded. The verifier's program on each tape uses real arithmetic and sign tests. The length of a reply is specified by the visible request. Paths, tapes and message lengths are polynomially bounded. We count as one real reply a tuple of $w_i\ge1$ real numbers. Purely Boolean messages are free in the sum below. We make no assertion about continuously distributed private coins.

\begin{corollary}\label{cor:ip}
Under the arithmetic lower bound in Theorem~\ref{th:sep}, every such interactive proof for the permanent graph with completeness $2/3$ and soundness $1/3$ requires, in the worst case,
\[
          \sum_{\text{real replies }i}\log(1+w_i)
                 =\Omega\!\left(\frac{(\log n)^2}{(\log\log n)^2}\right).
\]
Thus polynomial-width real replies require at least $\Omega(\log n/(\log\log n)^2)$ real reply rounds, even with arbitrary polynomially many intervening Boolean messages.
\end{corollary}
\begin{proof}
Pad the random tapes to equal length. Test whether some strategy wins on at least half the tapes. The gap makes this test exact, and prover randomness may be fixed by averaging. For each input the prover may choose a different strategy.

At a common visible history maintain a finite set of active tapes and a target integer number of wins. Disjoin over the possible verifier path segments on these tapes up to their next requests or terminal decisions, and over partitions of the requests by identical observations. Guard a proposed case by its path conditions and the equality or inequality of each relevant pair of observations. Each atomic comparison requires simulation of at most two tapes, with the shared real replies already present as variables. The resulting atomic circuits have polynomial size. On a fixed path all messages are rational expressions with the usual divisor guards.

Disjoin over integer lower quotas for the distinct request groups whose sum together with the terminal wins reaches the target. Conjoin the child tests. Within each group use a single common reply, expressed by a finite disjunction for Boolean choices and one existential block for a real tuple. Recurse on the group and its quota. This recursion terminates at the depth bound. A successful strategy gives these quotas. In the converse direction the child strategies combine because distinct visible histories cannot merge under perfect recall. Tapes still indistinguishable are kept in the same group.

The resulting formula is finite. Its Boolean size may be enormous. A single path pays for only one succession of replies. For adaptive schedules one can discard cases unrealizable for any input and replies satisfying the prefix guards, since this is a nonuniform existence argument. Theorem~\ref{th:sep} proves the claim. In particular the total number of real scalars in the worst case is $\Omega((\log n)^2/(\log\log n)^2)$, since $\log(1+w)\le w$ for natural logarithms.
\end{proof}

The public-coin bound of the real certificates project~\cite[Section 7]{EM} is $\Omega(\log\log n)$ rounds. The proof here works directly with the private information sets. It does not convert arbitrary protocols into nondeterministic certificates.

\section{Exact volume arbitrarily close to a box}

Dyer and Frieze~\cite{DF} reduced the permanent to exact volume in the classical computational setting. Here we use a polynomial family of real halfspace descriptions. The aim is a lower bound for the entire real polynomial hierarchy even at fixed combinatorial type.

\begin{corollary}\label{cor:cube}
Under the arithmetic lower bound in Theorem~\ref{th:sep}, exact Euclidean volume equality and either threshold comparison for halfspace descriptions of bounded full-dimensional polytopes lie outside $\PH_{\R}$. The lower bound holds already on simple combinatorial cubes in dimension $3n$ with $6n$ facets, in arbitrarily small neighborhoods of a box. It also holds for comparing two such volumes.
\end{corollary}

\begin{proof}
For $|X_{ij}|<1$ and $|t|<1/(2n)$ take coordinates $(u,v,z)\in\R^{3n}$ and impose
\[
  -1\le u_j\le 1,\qquad 0\le v_j\le 1+t u_j,\qquad
  0\le z_i\le 1+t\sum_{j=1}^n X_{ij}u_j .
\]
All upper widths are positive throughout the base box. Each endpoint pattern choosing at most one end per coordinate is realized with precisely those inequalities tight. Indeed, first choose the base coordinates and then the fiber coordinates. The active normals are independent by the triangular form. Thus these are exactly the faces with the incidences of a cube, and each inequality is a facet. At $t=0$ the box is $[-1,1]^n\times[0,1]^{2n}$. The coefficients and vertices depend continuously on the parameters, so any neighborhood of this box in the displayed description or in Hausdorff distance admits a nonempty open parameter patch. A fixed affine rescaling gives the same conclusion near the unit cube, with a known volume factor.

By integration the volume is the restriction of a polynomial of total degree at most $3n$,
\[
 V(t,X)=\int_{[-1,1]^n}\prod_{j=1}^n(1+t u_j)
               \prod_{i=1}^n\Big(1+t\sum_{j=1}^n X_{ij}u_j\Big)\,\dd u .
\]
The coefficient of $t^{2n}$ selects every linear term. If column $j$ is chosen $k_j$ times from the row factors, its exponent in $u_j$ is $1+k_j$. Symmetry forces every $k_j$ to be odd in a surviving term. Since their sum is $n$, they are all one. Each integral of $u_j^2$ is $2/3$, so
\[
                  [t^{2n}] V(t,X)=(2/3)^n\Per_n(X).            \tag{4}
\]
Suppose such a test lay in $\PH_{\R}$. Substituting these halfspaces uses polynomial cost. Theorem~\ref{th:transfer} would give a polynomial-size border template for $V$ because the test agrees with the volume polynomial on an open patch. For every choice of scalar slots the template has total degree at most $3n$. Take $3n+1$ copies with the same slots at distinct fixed values of $t$. A fixed linear combination extracts $[t^{2n}]$, and multiplication by $(3/2)^n$ gives the required scale. These are operations on the template, so the interpolation nodes need not belong to the patch. Linear coefficient extraction respects Zariski closure. The output degree in $X$ is at most $n$ even at arbitrary slots. This contradicts the imported lower bound by (4).

For comparison of two volumes use as the second polytope the original box with one unit side changed to $b/2^n$. It has volume $b$ and stays near the original box for $b$ near $2^n$. The local cylinder form of Theorem~\ref{th:transfer} applies after shrinking the parameter patch. This argument concerns exact tests on real parameters. It gives no numerical approximation or Boolean bit-model lower bound.
\end{proof}

\paragraph{Scope of the parallel upper bound.}
For the displayed family itself the volume graph and the threshold tests belong to $\PAR_{\R}$. Check the parameter bounds and expand the two products in parallel. Each monomial integral is a product of the one-dimensional moments, zero for odd exponents and $2/(j+1)$ for even exponent $j$. The index of a term uses $O(n\log(n+1))$ bits. Its exponents and coefficient are computable in polynomial time from that index. A balanced sum has polynomial depth and uniform wiring. Thus this family gives a second explicit separating language.

\appendix
\section{Why the presentation operations preserve cost}\label{sec:appendix}

We give details of the algebraic argument of Barez~\cite[Sections 3, 4 and 6]{B} in the form needed here. Only the parameter change, the cut and the graph extraction are needed from that construction. In particular no elimination of real quantifiers by complex projections is presumed.

\paragraph{Fields and derivatives.}
Start over the algebraic closure $K$ in $\C$ of a finitely generated field containing the given data, enlarged a finite number of times when independent constants are needed. Irreducible varieties over an algebraically closed field stay irreducible under such extensions. For $b$ independent parameters $u$ write
\[
  F_0=\overline{K(u)},\qquad
  F_i=\bigcup_{e\ge1} F_{i-1}((t_i^{1/e})).
\]
Use compatible roots. Let $H_i$ be the same construction with no $u$. These are algebraically closed fields by Newton--Puiseux in characteristic zero. Write $\rho$ for successive residues on the ring described in Section 2. Derivations $D_j$ in the parameters extend uniquely to the algebraic closure, commute there by uniqueness, and extend coefficientwise at every series level. They annihilate $H_i$ and preserve the residue ring, commuting with each residue. These statements follow one level at a time since differentiating coefficients does not lower any exponent.

\paragraph{Exact parameters.}
Let $p$ be the visible tuple at the chosen simple root and let $r$ be a tuple of $b$ polynomials in those coordinates. Assume $r(\rho p)$ is a transcendence basis of the variety's function field. Put $R_h=r(p)$ and take partial residues down to $R_0=r(\rho p)$. The matrix $D R_0$ is invertible since both $u$ and $R_0$ give differential bases in characteristic zero. Thus $D R_i$ is invertible at every level.

Use new independent parameters $v$ and the corresponding fields $F'_i$. We construct embeddings $\phi_i:F_i\to F'_i$ fixing $H_i$, sending $R_i$ to $v$ and inducing $\phi_{i-1}$ on outer residues. At level zero extend the identification of $R_0$ with $v$ to the algebraic closures. For the next level choose $s=t_i^{1/e}$ clearing the finitely many exponent denominators in the entries of $R_i$. On coefficients $c\in F_{i-1}$ use the Taylor homomorphism
\[
             c\longmapsto
             \sum_{\alpha\in\mathbb N^b}
                 \phi_{i-1}(D^\alpha c)\,\Delta^\alpha/\alpha! .
\]
Apply this to the coefficients of $R_i$ and set the resulting series equal to $v$. The constant equations hold at $s=\Delta=0$ and the Jacobian in $\Delta$ is $\phi_{i-1}(D R_{i-1})$. Recursion on powers of $s$ gives a solution $\Delta(s)$ with zero constant term. Apply this coefficient substitution to any Laurent series in a fractional power of $t_i$, passing to a common denominator with $e$. Each resulting coefficient is a finite sum because the input powers are bounded below and $\Delta(s)$ has positive order. This respects addition and multiplication by the Leibniz rule. Leading coefficients transform by $\phi_{i-1}$, so the map is injective and has the prescribed residue. Constant towers are fixed since all their parameter derivatives vanish.

Apply $\phi_h$ to the root of $E(u,a)=0$, make $u$ unknown and add $r(p)=v$. The Schur complement of $E_a$ is the image of $r_u-r_aE_a^{-1}E_u=D R_h$, as follows by differentiating the old equation. Hence the new root is simple and its residue remains generic. The old equations occur once. Neither the embeddings nor their series coefficients need to be computed by the circuit.

\paragraph{Projection.}
Choose independent coordinates $b_0$ giving a transcendence basis of the projected function field and extend them by visible coordinates $c$ to one for the source. Make $(b_0,c)$ exact. Treat $c$ as constants independent over $K$ by first identifying them with independent complex numbers, then enlarging $K$ to the algebraic closure of $K(c)$. The projected residues are algebraic over $K(b_0)$ before this change and retain transcendence degree $|b_0|$ afterwards. Thus they are generic on the projected closure. Hide the remaining coordinates.

\paragraph{Cut by a polynomial.}
Let $D$ be a chosen prime divisor in the zero set of a nonzero regular polynomial $g$ on a $b$-dimensional variety. Choose $b-1$ ambient coordinates $v$ algebraically independent on $D$. Then $(v,g)$ are independent on the variety. Otherwise divide a polynomial relation by the lowest power of $g$ and restrict to $D$. Make $(v,g)$ exact with last parameter $\lambda$. On the normalization choose a prime divisor above $D$. Its local ring is a discrete valuation ring with $\lambda$ of order $e>0$. Its residue field $L$ is finite separable over $K(v)$ since the divisor has dimension $b-1$. In the completion lift a primitive element of $L$ by Hensel's lemma, obtaining a coefficient field fixing $K(v)$. With uniformizer $\pi$ the completion is then $L[[\pi]]$. Write $\lambda=\pi^e b_1$ with $b_1$ a unit. Over $\overline{K(v)}$ the unit has an $e$-th root by Hensel's lemma. Sending the new uniformizer $\pi b_1^{1/e}$ to $s^{1/e}$ embeds the fraction field of the completion in the Puiseux field in $s$ and sends $\lambda$ to $s$.

In particular the function field embeds there with the required divisor residues. Extend to the algebraic closure and apply this embedding to the coefficients beneath all old series levels. The new variable $s$ is a constant slot whose residue is taken last. The old Jacobian determinant stays nonzero by injectivity. The old visible residues are regular at the divisor, and their new residues give its generic point. This proves the cut estimate including the singular case.

\paragraph{Extraction.}
On a polynomial graph make the $r$ input coordinates $X$ exact. Let $a_0$ be the chosen root, with visible output $y$, and put $J=E_a(X,a_0)$. Supply $X,a_0,J^{-1}$ and the original constants as scalar slots. In formal variables $Z$ recursively compute the degree-$j$ correction
\[
 a_j=-J^{-1}\left[E\left(X+Z,\sum_{i<j}a_i\right)\right]_j,
                 \qquad 1\le j\le d .
\]
The bracket selects homogeneous degree $j$. Adding $a_j$ changes the degree-$j$ error by $Ja_j$ and fixes lower degrees. This uniquely determines the Taylor expansion to degree $d$ because the formal Taylor map applied to $E(X,a_0)=0$ gives the same recursion. Its visible output has residue $f(X+Z)$ by commutation with differentiation. Feed $Z-X$ for $Z$ to obtain residue $f(Z)$.

Compute the brackets by truncated convolution at each gate, sharing previous corrections. The total cost is polynomial in $L+d+1$ for a size-$L$ system. The homogeneous arrays bound output degree for \emph{every} slot choice. To see membership in complex coefficient closure, embed the coefficient tower over $\overline{\C(X)}$ keeping the parameters independent of $\C$. Every complex polynomial identity on the template's coefficient image holds identically in the slots over any extension. Apply it at these series-valued slots, then pass to residues of the output coefficients, which are integral even if some slots have poles. This gives the same identity at $f$, proving the closure claim.

\section*{Acknowledgments and use of AI}
Sayed Barez directed the research. OpenAI Codex was used extensively to develop the arguments and write the manuscript. A separate Codex agent checked the proof outline and the extensions concerning block widths, private coins and volume. This was an internal AI check. The work has not been formally verified.


\begin{thebibliography}{9}
\small
\bibitem{B}
S.~Barez.
\href{https://hexagonmath.org/2612.01294v1}{\emph{The permanent graph lies outside the complex polynomial hierarchy}}.
Hexagon 2612.01294v1, 11 December 2026. Sections 3, 4 and 6.

\bibitem{BCJM}
O.~Bournez, F.~Cucker, P.~Jacob\'e de Naurois and J.-Y.~Marion.
\href{https://members.loria.fr/JYMarion/files/Research/Publications/Articles/entcsICC03.pdf}{\emph{Safe Recursion Over an Arbitrary Structure: PAR, PH and DPH}}.
Section 6, inclusion diagram for the real field.

\bibitem{Bu}
P.~B\"urgisser.
\href{https://arxiv.org/abs/1812.06828}{\emph{The complexity of factors of multivariate polynomials}}.
Foundations of Computational Mathematics \textbf{4} (2004), corrected version arXiv:1812.06828, Corollary 1.5.

\bibitem{DF}
M.~E.~Dyer and A.~M.~Frieze.
\href{https://doi.org/10.1137/0217060}{\emph{On the complexity of computing the volume of a polyhedron}}.
SIAM Journal on Computing \textbf{17} (1988), 967--974.

\bibitem{EM}
S.~Everett, project repository.
\href{https://github.com/samueleverett01/NP_R-neq-PAR_R}{\emph{$\mathsf{NP}_{\R}\ne\PAR_{\R}$, $\Sigma_2^{\R}\ne\PAR_{\R}$, and $\mathsf{BIP}_{\R}\ne\PAR_{\R}$}}.
2026. The manuscript credits work with Claude Fable 5.2 and Astra 6.2 and an initial discussion with D.~Mithal. See Sections 2, 6 and 7 and the
\href{https://github.com/samueleverett01/NP_R-neq-PAR_R/blob/main/sections/open.tex}{open problems}.

\bibitem{GW}
Z.~Guo and S.~Wang.
\href{https://eccc.weizmann.ac.il/report/2025/052/revision/2/download/}{\emph{Deterministic Depth-4 PIT and Normalization}}.
ECCC TR25-052, revision 2, Lemma 2.13, crediting Heintz--Schnorr and Heintz.

\bibitem{O}
OpenAI.
\href{https://github.com/openai/math/blob/main/preprints/Circuit-lower-bounds-for-Hamiltonian-cycle-and-the-permanent-November-24-2026/paper.pdf}{\emph{Circuit lower bounds for Hamiltonian cycle and the permanent}}.
24 November 2026 edition, Theorem 1.1 and the definition of degree-component border size immediately following it.
\end{thebibliography}
\end{document}